\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{shapes.geometric}
\definecolor{unknownK}{gray}{0.92}
\definecolor{ruledBefore}{RGB}{236,170,166}
\definecolor{ruledNow}{RGB}{194,44,40}
\definecolor{holdsK}{RGB}{32,215,72}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\hypersetup{pdftitle={Smale's mean value constant (1981) equals 4},pdfauthor={Dave Goel}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\D}{\mathbb{D}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\dist}{\operatorname{dist}}

\title{Smale's mean value constant (1981) equals 4}
\author{Dave Goel}

\usepackage{enumitem}
\usepackage{xurl}
\begin{document}

\maketitle
\thispagestyle{empty}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_smale-mean-value-constant-equals-4/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-11-10, 12:55 UTC} --- v2.50: \href{https://doi.org/10.5281/zenodo.24069885}{doi:10.5281/zenodo.24069885} (latest \href{https://doi.org/10.5281/zenodo.24069884}{24069884}) $\cdot$ \href{https://github.com/david44hello/paper_smale-mean-value-constant-equals-4/tree/v2.50}{GitHub v2.50}
\item \textbf{2026-12-07, 20:46 UTC} --- v3.20: \href{https://doi.org/10.5281/zenodo.24952696}{doi:10.5281/zenodo.24952696} $\cdot$ \href{https://hexagonmath.org/2611.00282}{Hexagon 2611.00282}
\item \textbf{2026-12-20, 17:38 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25458095}{doi:10.5281/zenodo.25458095} $\cdot$ \href{https://github.com/david44hello/paper_smale-mean-value-constant-equals-4/tree/v4}{GitHub v4}
\item \textbf{2026-12-23, 01:32 UTC} --- v5: \href{https://doi.org/10.5281/zenodo.25548473}{doi:10.5281/zenodo.25548473} $\cdot$ \href{https://github.com/david44hello/paper_smale-mean-value-constant-equals-4/tree/v5}{GitHub v5}
\end{itemize}
Expanded version, with further results~\cite{Gexp}: \url{https://hexagonmath.org/2611.00283}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_smale-mean-value-constant-equals-4/tree/v3.10/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; registered on Palomar at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-11-12-000015&version=1} ). All 3 checked statements (Theorem~1.1 as printed, and its two conclusions for polynomials with derivative 1 at the origin) are proved unconditionally using only Lean's three standard axioms.}
\setcounter{footnote}{2}

\begin{center}
\footnotesize \href{https://doi.org/10.5281/zenodo.24069885}{November 6, 2026, 09:08 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/REAYE.NMDCV}{mathpreprints.org/REAYE.NMDCV}
\end{center}

\begin{abstract}
For a complex polynomial $p$ of degree $d\ge 2$ with $p(0)=0$ and $p'(0)\ne 0$, let $S(p)$ be the minimum of $|p(c)/(c\,p'(0))|$ over the critical points $c$ of $p$, and let $K(d)$ be the supremum of $S(p)$ over all such $p$ of degree $d$. In 1981 Smale proved that $K(d)\le 4$ for every $d$, and asked whether $4$ can be replaced by $1$. We prove that Smale's mean value constant $\sup_dK(d)$ equals $4$ and that $K(d)\to4$ as $d\to\infty$, combining a reduction due to Jatar and Ng with an explicit construction. Each $K(d)$ is known to be below $4$, so the supremum is not attained.\footnotemark[2]
\end{abstract}

\section{Introduction}

Let $p$ be a complex polynomial of degree $d\ge 2$ with $p(0)=0$ and $p'(0)\neq 0$. A \emph{critical point} of $p$ is a zero of $p'$; since $p'(0)\ne0$, no critical point is $0$. Compare, at each critical point $c$, the slope $p(c)/c$ of the chord from $0$ to $c$ with the slope $p'(0)$ at $0$, and put
\[
S(p):=\min_{p'(c)=0}\left|\frac{p(c)}{c\,p'(0)}\right| .
\]
Any point where the derivative does not vanish can be moved to $0$ by a translation, and subtracting a constant then gives $p(0)=0$, so the normalization loses nothing. Smale's mean value theorem \cite{Smale1981} says that $S(p)\le 4$ for every such $p$. For $d\ge 2$ let
\[
K(d):=\sup\{S(p):\deg p=d\},\qquad K^*:=\sup_{d\ge 2}K(d).
\]
Thus $K(d)$ is the best constant in Smale's theorem for degree $d$, and $K^*$, \emph{Smale's mean value constant}, is the best constant for all degrees. Jatar and Ng \cite{JatarNg} call it $M$. The polynomial $z+z^d$ has $S=1-1/d$, so $K^*\ge 1$, and Smale asked whether $K^*=1$ \cite[Part~III, Problem~1E, p.~33]{Smale1981} (see also \cite{Smale2000}). Smale listed this question again, as Add.~1 (Mean Value Problem), in the addenda to the second version of \emph{Mathematical problems for the next century}~\cite[p.~21]{Smale1998}; more recently, it appeared as Problem~6.23 in the problem list of Georgiev, G\'omez-Serrano, Tao, and Wagner~\cite{GGTW2025}. Moreover $K(d)$ does not decrease with $d$ \cite{Crane2006}. The idea is that adding $\varepsilon z^{d+1}$ to $p$, with $\varepsilon$ small, moves the old critical points and the quotients $|p(c)/(c\,p'(0))|$ there only slightly, and creates one new critical point, of modulus of order $1/\varepsilon$, where this quotient is large. So $\lim_d K(d)$ exists and equals $K^*$.

\begin{theorem}\label{thm:main}
$\displaystyle K^*=\lim_{d\to\infty}K(d)=4$.
\end{theorem}

So for every number $a<4$ there is a polynomial with $|p(c)/(c\,p'(0))|>a$ at \emph{every} critical point~$c$.

The proof is not effective: for a given $a<4$ it gives no bound on the least $d$ with $K(d)>a$. The supremum is not attained: $K(d)\le 4^{(d-2)/(d-1)}<4$ \cite{BeardonMindaNg}, and $K(d)<4-2.263/\sqrt d$ for $d\ge 8$ \cite{Crane2007}.

\begin{figure}[t!]
\centering
\begin{tikzpicture}[font=\small]

\begin{scope}[shift={(0.05, 6.12)}]
  \draw[fill=ruledBefore, draw=black!50, thin] (-2.75, -0.13) rectangle (-2.42, 0.13);
  \node[anchor=west, font=\scriptsize] at (-2.33, 0.0) {Ruled out at prior stages};

  \draw[fill=ruledNow, draw=black!70, thin] (1.35, -0.13) rectangle (1.68, 0.13);
  \node[anchor=west, font=\scriptsize] at (1.77, 0.0) {Ruled out at this stage};

  \draw[fill=unknownK, draw=black!50, thin] (5.25, -0.13) rectangle (5.58, 0.13);
  \node[anchor=west, font=\scriptsize] at (5.67, 0.0) {Not ruled out};

  \node[star, star points=5, star point ratio=2.25, fill=holdsK, draw=black, line width=0.65pt, inner sep=1.9pt] at (7.95, 0.0) {};
  \node[anchor=west, font=\scriptsize] at (8.22, 0.0) {Proved exact value ($K^*=4$)};
\end{scope}

\begin{scope}[x=2.42cm, y=1.0cm]

\fill[ruledNow]  (0.50, 4.45) rectangle (1.00, 5.20);
\fill[unknownK]  (1.00, 4.45) rectangle (4.00, 5.20);
\fill[ruledNow]  (4.00, 4.45) rectangle (4.50, 5.20);
\draw[line width=0.6pt] (0.50, 4.45) rectangle (4.50, 5.20);
\node[left, align=right, inner sep=8pt] at (0.50, 4.825) {\textbf{(a) Smale 1981} \cite{Smale1981}};
\node[font=\scriptsize\bfseries, text=white] at (0.75, 4.825) {$<\!1$};
\node[font=\scriptsize\bfseries, text=white] at (4.25, 4.825) {$>\!4$};
\node[text=black!85] at (2.50, 4.825) {Not ruled out:\quad $1 \le K^* \le 4$};
\node[above right, inner sep=2pt, font=\footnotesize] at (1.04, 5.28) {Smale's conjecture $K^*=1$};

\fill[ruledBefore] (0.50, 3.05) rectangle (1.00, 3.80);
\fill[ruledNow]    (1.00, 3.05) rectangle (1.1018586, 3.80);
\fill[unknownK]    (1.1018586, 3.05) rectangle (4.00, 3.80);
\fill[ruledBefore] (4.00, 3.05) rectangle (4.50, 3.80);
\draw[line width=0.45pt, black!70] (1.1018586, 3.05) -- (1.1018586, 3.80);
\draw[line width=0.6pt] (0.50, 3.05) rectangle (4.50, 3.80);
\node[left, align=right, inner sep=8pt] at (0.50, 3.425) {\textbf{(b) Oct.\ 2026} \cite{LeanMVP,AdamczewskiColbrook,JatarNg}\\[-1pt]\scriptsize Adamczewski--Colbrook;\\[-1pt]\scriptsize Jatar--Ng};
\node[text=black!85] at (2.55, 3.425) {$1.1018 < K^* \le 4$};
\draw[->, >=stealth, line width=0.65pt, ruledNow] (1.30, 4.02) -- (1.06, 3.82);
\node[anchor=west, font=\scriptsize, inner sep=1pt] at (1.33, 4.04) {$K^*=1$ disproved \cite{LeanMVP,AdamczewskiColbrook}; $K^*>1.1018$ \cite{JatarNg}};

\fill[ruledBefore] (0.50, 1.65) rectangle (1.1018586, 2.40);
\fill[ruledNow]    (1.1018586, 1.65) rectangle (1.1559837, 2.40);
\fill[unknownK]    (1.1559837, 1.65) rectangle (4.00, 2.40);
\fill[ruledBefore] (4.00, 1.65) rectangle (4.50, 2.40);
\draw[line width=0.45pt, black!70] (1.1559837, 1.65) -- (1.1559837, 2.40);
\draw[line width=0.6pt] (0.50, 1.65) rectangle (4.50, 2.40);
\node[left, align=right, inner sep=8pt] at (0.50, 2.025) {\textbf{(c) Goel 2026} \cite{Goel1159}};
\node[text=black!85] at (2.58, 2.025) {$1.1559 < K^* \le 4$};
\draw[->, >=stealth, line width=0.65pt, ruledNow] (1.36, 2.62) -- (1.135, 2.42);
\node[anchor=west, font=\scriptsize, inner sep=1pt] at (1.39, 2.64) {Extended to $K^*>1.1559$ \cite{Goel1159}};

\fill[ruledBefore] (0.50, 0.25) rectangle (1.1559837, 1.00);
\fill[ruledNow]    (1.1559837, 0.25) rectangle (4.00, 1.00);
\fill[ruledBefore] (4.00, 0.25) rectangle (4.50, 1.00);
\draw[line width=0.6pt] (0.50, 0.25) rectangle (4.50, 1.00);
\node[left, align=right, inner sep=8pt] at (0.50, 0.625) {\textbf{(d) This paper}\\[-1pt]\scriptsize Theorem~\ref{thm:main}};
\node[font=\footnotesize\bfseries, text=white] at (2.48, 0.625) {All remaining values $< 4$ ruled out};

\draw[line width=1.8pt, black] (1.00, -0.20) -- (1.00, 5.26);
\draw[line width=1.8pt, black] (4.00, -0.20) -- (4.00, 5.26);

\filldraw[fill=white, draw=black, line width=0.9pt] (1.00, 4.825) circle (4.0pt);

\node[star, star points=5, star point ratio=2.25, fill=white, draw=white, line width=2.0pt, inner sep=4.0pt] at (4.00, 0.625) {};
\node[star, star points=5, star point ratio=2.25, fill=holdsK, draw=black, line width=0.9pt, inner sep=3.4pt] at (4.00, 0.625) {};
\node[anchor=west, align=left, font=\small\bfseries, text=black] at (4.55, 0.625) {$K^*=4$\\[-1pt]\scriptsize(exact)};

\draw[line width=0.6pt] (0.50, -0.20) -- (4.50, -0.20);
\foreach \k in {1,2,3,4} {
  \draw[line width=0.6pt] (\k, -0.12) -- (\k, -0.28) node[below, font=\small] {$\k$};
}
\node[below, font=\footnotesize, text=black!80] at (2.50, -0.68) {Value of Smale's mean value constant $K^* := \sup_{d\ge 2} K(d)$ (to scale)};
\end{scope}

\end{tikzpicture}
\caption{History of bounds on Smale's mean value constant $K^*$, to scale. Bold red marks values newly ruled out at each stage, pale red marks values already ruled out earlier, and light grey marks the remaining open interval; the heavy black bars mark Smale's 1981 interval $1\le K^*\le 4$. Smale conjectured $K^*=1$ (white dot), which was disproved in 2026 \cite{LeanMVP, AdamczewskiColbrook}, with lower bounds improved to $1.1018$ \cite{JatarNg} and $1.1559$ \cite{Goel1159}. Theorem~\ref{thm:main} rules out the entire remaining open interval below~$4$, pinning $K^*$ to the single exact value~$4$ (green star).}
\label{fig:result}
\end{figure}

\begin{table}[t!]
\centering
\caption{Summary of results on Smale's mean value constant: prior state of knowledge (left) versus this paper (right). Here $g$ is any bounded univalent function on $\D$ with $g(0)=0$, $g'(0)=1$, and unrestricted limit $g(1)$ at~$1$; the constants $A,M,B,B_1$ are those of \cite{JatarNg}.}
\label{tab:before-after}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Quantity / question & Before this paper & After (this paper) \\
\midrule
Smale's constant $K^*$ & $1.1559 < K^* \le 4$ \cite{Goel1159,Smale1981} & $K^* = \lim_{d\to\infty} K(d) = 4$ (Theorem~\ref{thm:main}) \\
Univalent lower bound & Specific examples ($>1.1018$ \cite{JatarNg}; $>1.1559$ \cite{Goel1159}) & $K^* \ge 1/|g(1)|$ (Theorem~\ref{thm:general}) \\
Jatar--Ng constant $A$ & $A = M = K^*$; open if $A$ gives larger bound \cite{JatarNg} & $A = M = K^* = 4$ (Theorem~\ref{thm:main}) \\
Blaschke constant $B$ & $B_1 < \sqrt{7/5}$, $B = M$; open if $B_1=B$ \cite{JatarNg} & $B = 4$, hence $B_1 < B$ (Section~\ref{sec:discussion}) \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Notation}
$\D$ is the open unit disc and $\T$ the unit circle. A \emph{Jordan domain} is a bounded domain whose boundary is a Jordan curve, and it is \emph{analytic} if that curve is analytic. A function is \emph{univalent} if it is holomorphic and injective. Koebe's quarter theorem says that if $g$ is univalent on $\D$ and $g(0)=0$, then $g(\D)$ contains the disc of radius $|g'(0)|/4$ about $0$; the growth theorem gives the lower bound $|g(t)|\ge|g'(0)|\,|t|/(1+|t|)^2$ on $\D$. The \emph{Koebe function} $k(t)=t/(1+t)^2$ is univalent on $\D$ and maps it onto $\C\setminus[1/4,\infty)$. The boundary point of $k(\D)$ nearest $0$ is $1/4=\lim_{t\to1}k(t)$.

\subsection*{Earlier work}
Theorem~\ref{thm:main} settles the exact value $K^*=4$ across all degrees, closing the unresolved interval $(1.1559,4]$ and answering the questions of Jatar and Ng \cite[Section~9]{JatarNg} whether $M=4$, whether their Blaschke constants satisfy $B_1=B$ (Section~\ref{sec:discussion}), and whether ``one can get a larger lower bound of $M$ through $A$'' (where $A$ is the supremum defined below; see Figure~\ref{fig:result} and Table~\ref{tab:before-after}). In 2026, Smale's conjecture $K^*=1$ was disproved \cite{LeanMVP, AdamczewskiColbrook}, Jatar and Ng proved $K^*>1.1018$ \cite{JatarNg}, and the author proved $K^*>1.1559$ \cite{Goel1159}.

Our proof rests on a reduction due to Jatar and Ng \cite[Proposition~4.3, Theorem~4.4]{JatarNg} (Proposition~\ref{prop:bridge} below). The reduction replaces polynomials by functions with nonvanishing derivative near the closure of a domain; it goes back to the construction of \cite{LeanMVP, AdamczewskiColbrook} (see \cite[Proposition~6.4]{AdamczewskiColbrook}). Jatar and Ng show that $K^*$ equals the supremum $A$ of $\inf_{\partial\Omega}|f(z)/z|$ over such functions $f$ on analytic Jordan domains $\Omega\ni0$, normalized by $f(0)=0$ and $f'(0)=1$; in their notation our construction yields $A\ge4$, hence $A=M=4$. Theorem~5.1 of \cite{JatarNg} shows that a different constant, the one in Smale's Problem~1A, equals~$4$; see Remark~\ref{rem:names}.

\subsection*{The idea of the proof}
By Proposition~\ref{prop:bridge}, it is enough to find, for each $a<4$, an analytic Jordan domain $\Omega\ni 0$ and a function $f$, holomorphic near $\overline\Omega$, with $f(0)=0$, $f'(0)=1$ and $f'\ne 0$ on $\overline\Omega$ such that $|f(z)/z|>a$ on $\partial\Omega$. For $a>1$ the function $f$ must have zeros other than $0$ on $\overline\Omega$, so it is not injective (Remark~\ref{rem:noninj}). We look for $f$ of the form $f=(W'(0)/F'(0))\,F\circ W^{-1}$, where $W$ is univalent on $\D$ with $W(0)=0$ and $\Omega=W(\rho\D)$ for some $\rho<1$ close to $1$. If $t_0$ is a point of the circle $\rho\T$ where $|F|$ is least, then the value of $|f(z)/z|$ at $z=W(t_0)$ is
\[
\frac{|F(t_0)|}{|F'(0)|}\cdot\frac{|W'(0)|}{|W(t_0)|}.
\]
The first factor is at most $\rho$, by Schwarz's lemma: the branch of $F^{-1}$ with value $0$ at $0$ extends to the disc $\{|v|<|F(t_0)|\}$ with values in $\rho\D$ (by analytic continuation of the inverse branch, using $F'\ne0$; see Remark~\ref{rem:why4}), so $|F(t_0)|\le\rho|F'(0)|$. The second is at most $(1+\rho)^2/\rho$, by Koebe's growth theorem. So this value is at most $(1+\rho)^2<4$. Our construction makes both bounds nearly sharp at the same point; this is possible because $F$ and $W$ can be chosen separately. The only link between them is a set of $n$ points of $\T$, the $n$-th roots $b_1,\dots,b_n$ of $-1$: near them $|F|$ dips, and there $|W|$ must be close to its smallest possible size.

We take $W=g\circ\phi-g(\phi(0))$, where $g$ is a function close to the Koebe function and $\phi$ is an explicit univalent self-map of $\D$, with $\phi(0)$ close to $0$ and $\phi'(0)$ close to $1$, whose limit at \emph{each} of the points $b_j$ is the single point $1$. The image $\phi(\D)$ is the disc with $n$ thin walls removed, and the channels between the walls all lead to the point $1$. Since $g$ sends $1$ to the boundary point nearest $0$, the second factor is close to $4$ at each $b_j$. We construct $F$ with $F'(0)$ close to $1$ and with $|F|$ large near the whole circle, except near the points $b_j$, where $|F|$ drops to about $1$. Away from these points $|F|$ is so large that $|f(z)/z|$ is large. Our function $F$ is built from an entire function $E$ with $E'(\xi)=\exp(\xi^n)(1-\xi^n/c_{\sigma})$, where $c_{\sigma}$ is a large constant (Section~\ref{sec:F}). Figure~\ref{fig:scheme} shows the two pieces.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1]
\begin{scope}[xshift=-3.6cm]
\draw (0,0) circle (1.7);
\foreach \ang in {36,108,180,252,324} {
  \draw[line width=2.4pt] (\ang-5:1.7) arc (\ang-5:\ang+5:1.7);
}
\node at (36:1.95) {\small $b_1$};
\node at (0,0.25) {$\D$};
\fill (0,0) circle (1.2pt) node[below] {$0$};
\node at (0,-2.25) {\small $|F|$ dips to about $1$ near the $b_j$};
\end{scope}
\draw[->] (-1.2,0) -- (-0.1,0) node[midway,above] {\small $\phi$};
\begin{scope}[xshift=2.2cm]
\fill[black!10] (0,0) circle (1.7);
\draw (0,0) circle (1.7);
\draw[line width=0.7pt] plot[smooth] coordinates {(1.698,0.057) (1.696,0.087) (1.691,0.134) (1.68,0.204) (1.652,0.31) (1.59,0.462) (1.458,0.663) (1.24,0.858)};
\draw[line width=0.7pt] plot[smooth] coordinates {(1.699,0.057) (1.697,0.087) (1.692,0.134) (1.681,0.205) (1.656,0.311) (1.598,0.466) (1.473,0.675) (1.229,0.912) (0.834,1.09) (0.359,1.096) (-0.044,0.927) (-0.121,0.87)};
\draw[line width=0.7pt] plot[smooth] coordinates {(1.699,0.057) (1.697,0.087) (1.693,0.134) (1.683,0.205) (1.659,0.312) (1.606,0.47) (1.489,0.687) (1.253,0.945) (0.854,1.163) (0.341,1.215) (-0.129,1.063) (-0.441,0.809) (-0.607,0.566) (-0.686,0.38) (-0.733,0.177) (-0.746,0.0)};
\draw[line width=0.7pt] plot[smooth] coordinates {(1.699,0.057) (1.697,0.087) (1.693,0.134) (1.684,0.205) (1.663,0.313) (1.614,0.473) (1.506,0.697) (1.282,0.977) (0.883,1.24) (0.332,1.349) (-0.212,1.226) (-0.599,0.958) (-0.814,0.681) (-0.918,0.46) (-0.981,0.216) (-0.998,-0.04) (-0.966,-0.294) (-0.889,-0.532) (-0.775,-0.744) (-0.617,-0.94) (-0.376,-1.137) (-0.325,-1.168)};
\draw[line width=0.7pt] plot[smooth] coordinates {(1.699,0.057) (1.697,0.087) (1.694,0.134) (1.686,0.205) (1.667,0.314) (1.623,0.476) (1.523,0.707) (1.313,1.007) (0.921,1.318) (0.338,1.498) (-0.291,1.423) (-0.775,1.15) (-1.057,0.833) (-1.198,0.567) (-1.285,0.268) (-1.308,-0.05) (-1.264,-0.364) (-1.159,-0.655) (-1.005,-0.907) (-0.798,-1.13) (-0.491,-1.338) (-0.091,-1.477) (0.356,-1.496) (0.777,-1.388) (1.112,-1.193) (1.343,-0.973)};
\fill (1.7,0) circle (1.4pt) node[right] {\small $1$};
\fill (0,0) circle (1.2pt) node[below] {$0$};
\node at (0,-2.25) {\small $\phi(\D)$, with its walls};
\end{scope}
\end{tikzpicture}
\caption{The construction for $n=5$, not to scale; the walls are drawn far apart. On the left is the unit disc; the thick arcs mark the neighbourhoods of the points $b_j$. On the right is $\phi(\D)$, the disc minus $5$ arcs of circles tangent to $\T$ at the point~$1$. The map $\phi$ sends points near each $b_j$ into a channel between neighbouring walls, or between the outermost wall and $\T$, close to the point $1$. The function $g$, close to the Koebe function, then sends the point $1$ to the boundary point nearest $0$.}
\label{fig:scheme}
\end{figure}

The main step is the following theorem, which we prove in Section~\ref{sec:proof}. For a function $g$ on $\D$ we write $g(1):=\lim_{t\to1,\,t\in\D}g(t)$, when this limit exists. We need the unrestricted limit, not only the radial or nontangential one, because $\phi(t)$ tends to $1$ tangentially to $\T$ as $t\to b_j$.

\begin{theorem}\label{thm:general}
Let $g$ be a bounded univalent function on $\D$ with $g(0)=0$ and $g'(0)=1$, and suppose that $g$ has a limit $g(1)$ at the point $1$. Then $K^*\ge 1/|g(1)|$.
\end{theorem}

The point $g(1)$ is not in $g(\D)$, since $g$ is open and injective, so it lies on $\partial g(\D)$; hence $|g(1)|\ge1/4$ by Koebe's theorem, and the lower bound $1/|g(1)|$ never exceeds $4$.

\section{From polynomials to pairs of functions on the disc}

The following proposition is due to Jatar and Ng \cite[Proposition~4.3]{JatarNg}. For completeness we include the proof.

\begin{proposition}\label{prop:bridge}
Let $\Omega$ be an analytic Jordan domain with $0\in\Omega$. Let $f$ be holomorphic on a neighbourhood of $\overline\Omega$, with $f(0)=0$, $f'(0)=1$ and $f'\neq 0$ on $\overline\Omega$. If $a>0$ and $|f(z)/z|>a$ on $\partial\Omega$, then $K^*>a$.
\end{proposition}

The proof uses the following form of Hilbert's lemniscate theorem \cite{Hilbert,NagyTotik}.

\begin{lemma}\label{lem:lemniscate}
In a closed topological annulus there is a nonconstant polynomial $q$ such that the whole set $\{|q|=1\}$ is an analytic Jordan curve in the interior of the annulus, separating its two boundary components. For such a $q$, $|q|<1$ inside this curve and $|q|>1$ outside it, and all zeros and all critical points of $q$ lie inside it.
\end{lemma}

\begin{proof}
We derive this single-curve form from the classical proof. Take an analytic Jordan curve in the interior of the annulus that separates its boundary components, and let $X$ be the closed region bounded by this curve. Let $G_X$ be the Green function of $\C\setminus X$ with pole at $\infty$; it has no critical point, since the complement of $X$ in the Riemann sphere is simply connected, so that $G_X$ is the logarithm of the modulus of a conformal map of $\C\setminus X$ onto $\{|w|>1\}$. Fix $\gamma>0$ so small that the set $\{0<G_X\le2\gamma\}$ lies in the interior of the annulus. Let $Q_j$ be a monic Fekete polynomial of degree $j$ of $X$, and put $q_j:=(e^{\gamma}\operatorname{cap}X)^{-j}Q_j$, where $\operatorname{cap}X$ is the capacity of $X$. Put $u_j:=j^{-1}\log|q_j|-(G_X-\gamma)=j^{-1}\log|Q_j|-\log\operatorname{cap}X-G_X$. The zeros of $Q_j$ (the Fekete points) lie on $\partial X$, so each $u_j$ is harmonic on $\C\setminus X$; it extends harmonically to $\infty$ with $u_j(\infty)=0$, since $Q_j$ is monic and $G_X(z)=\log|z|-\log\operatorname{cap}X+o(1)$. By the Bernstein--Walsh inequality, $u_j\le\varepsilon_j:=j^{-1}\log\|Q_j\|_X-\log\operatorname{cap}X$ on $\C\setminus X$, and $\varepsilon_j\to0$ \cite[Theorems~5.5.2, 5.5.4 and~5.5.7]{Ransford}. So $\varepsilon_j-u_j$ is a nonnegative harmonic function on $(\C\setminus X)\cup\{\infty\}$ with value $\varepsilon_j$ at $\infty$, and Harnack's inequality on the compact set $\{G_X\ge\gamma/4\}\cup\{\infty\}$ gives $0\le\varepsilon_j-u_j\le V_0\varepsilon_j$ there, with $V_0$ independent of $j$. Hence $u_j\to0$ uniformly on $\{G_X\ge\gamma/4\}$, including near $\infty$, and, by the interior estimates for harmonic functions, its first derivatives tend to $0$ uniformly on $\{\gamma/2\le G_X\le2\gamma\}$. Consider three regions, for large $j$.
\begin{itemize}
\item On the collar $\{\gamma/2\le G_X\le2\gamma\}$ the gradient of $G_X$ does not vanish. The gradient lines of $G_X$ make the collar a product of $\{G_X=\gamma\}$ with an interval. Along each of them, parametrized by arc length, $j^{-1}\log|q_j|$ increases (its derivative tends to $|\nabla G_X|>0$, uniformly on the compact collar) from about $-\gamma/2$ to about $\gamma$, so it vanishes exactly once. Hence $\{|q_j|=1\}$ meets the collar in a graph over $\{G_X=\gamma\}$ along the gradient lines, that is, in one Jordan curve close to $\{G_X=\gamma\}$; it is analytic, since $q_j\ne0$ and $\nabla\log|q_j|\ne0$ in the collar.
\item On $\{G_X\ge2\gamma\}$, up to $\infty$, we have $j^{-1}\log|q_j|\ge\gamma/2$, so $|q_j|>1$.
\item On $\{G_X\le\gamma/2\}$, which contains $X$, the Bernstein--Walsh inequality $|Q_j|\le\|Q_j\|_X\,e^{jG_X}$ \cite[Theorem~5.5.7(a)]{Ransford} and $\|Q_j\|_X^{1/j}\to\operatorname{cap}X$ \cite[Theorems~5.5.2 and~5.5.4]{Ransford} give $|q_j|<1$.
\end{itemize}
So $q:=q_j$ has the required property.

For such a $q$, $|q|<1$ inside this curve and $|q|>1$ outside it, by the maximum principle and connectedness. Since $|q|>1$ outside the curve, all $\deg q$ zeros of $q$ lie inside it; so $q$ maps the inside of the curve onto $\D$ as a proper map of degree $\deg q$, and by the Riemann--Hurwitz formula it has $\deg q-1$ critical points there, and these are all of them.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:bridge}]
\emph{Step 1: a polynomial close to $f$.} By continuity we can find $h>0$ and the closure $N$ of a Jordan domain, with $\overline\Omega\subset\operatorname{int}N$, such that $f$ is holomorphic near $N$, $f'\ne 0$ on $N$, and $|f(z)/z|>a+2h$ on $N\setminus\Omega$. Since $\C\setminus N$ is connected, Runge's theorem gives polynomials converging to $f$ uniformly near $N$, and by Cauchy's estimates their derivatives converge on $N$. Subtracting the constant term, we obtain a polynomial $p$ with $p(0)=0$, with $p'\neq0$ on $N$, with $|p(z)/z|>a+h$ on $N\setminus\Omega$, and with $|p'(0)|<(a+h)/(a+h/2)$.

\emph{Step 2: a lemniscate.} Apply Lemma~\ref{lem:lemniscate} to the closed annulus $N\setminus\Omega$. We obtain a polynomial $q$ whose lemniscate $\{|q|=1\}$ is a Jordan curve in the interior of this annulus. Then $\overline\Omega$ lies inside the curve, so $|q|<1$ on $\overline\Omega$. Moreover $zq'(z)\neq 0$ on the curve and outside it, because $0$ and all critical points of $q$ lie inside. Fix $\nu\in(0,1)$ so small that the compact set $A_\nu:=\{1-\nu\le|q|\le 1+\nu\}$ lies in $\operatorname{int}N\setminus\overline\Omega$, and so that $\{|q|<1-\nu\}$ contains $\overline\Omega$ and every critical point of $q$.

\emph{Step 3: the polynomials $H_m$.} Let $H_m:=p+zq^m$, a polynomial of degree $m\deg q+1$ once $m$ is large. Then $H_m(0)=0$, and
\[
H_m'=p'+q^{m-1}\,(q+mzq').
\]
We show that for all large $m$ every critical point of $H_m$ lies in $A_\nu$.

(i) On $\{|q|\le 1-\nu\}$, a compact subset of $N$, we have $m|q|^{m-1}\to 0$ uniformly, so $H_m'\to p'$ uniformly. Since $p'\neq 0$ on $N$, the polynomial $H_m$ has no critical point there.

(ii) On $\{|q|\ge 1+\nu\}$ the polynomial $zq'$ has no zero, and it has the same degree as $q$. Hence there are positive constants $V_1,V_2,V_3$ with $|zq'|\ge V_1(1+|z|)^{\deg q}$, with $|q|\ge V_2(1+|z|)^{\deg q}$ and with $|q/(zq')|\le V_3$ on this set. So $|q+mzq'|\ge (m/2)|zq'|$ for large $m$. Let $d_1:=\deg p'$, so that $|p'|\le V_4(1+|z|)^{d_1}$ on this set for some $V_4$, and let $m-1\ge d_1$. Since $|q|\ge1+\nu$ there, $|q|^{m-1}\ge(1+\nu)^{m-1-d_1}|q|^{d_1}$, and $|q|^{d_1}\ge V_2^{d_1}(1+|z|)^{d_1\deg q}\ge V_2^{d_1}(1+|z|)^{d_1}$. With $|q+mzq'|\ge(m/2)V_1(1+|z|)^{\deg q}\ge(m/2)V_1$ we get
\[
\bigl|q^{m-1}(q+mzq')\bigr|\ \ge\ (1+\nu)^{m-1-d_1}\,V_2^{d_1}(1+|z|)^{d_1}\cdot\frac{m}{2}\,V_1\ >\ V_4(1+|z|)^{d_1}\ \ge\ |p'|
\]
for large $m$, uniformly on this set. So there is no critical point there.

(iii) Therefore every critical point $c$ of $H_m$ lies in $A_\nu$. On $A_\nu$ we have $|zq'|\ge V_5>0$, $|q|\le 2$ and $|p'|\le V_6$, so $H_m'(c)=0$ gives
\[
|q(c)|^{m-1}=\frac{|p'(c)|}{|q(c)+mcq'(c)|}\le\frac{2V_6}{V_5 m}
\]
for large $m$, and hence $|q(c)|^m=O(1/m)$. Since $H_m(c)/c=p(c)/c+q(c)^m$ and $c\in N\setminus\Omega$, we obtain $|H_m(c)/c|\ge a+h-O(1/m)$, uniformly over the critical points. Finally $H_m'(0)=p'(0)+q(0)^m\to p'(0)$, because $|q(0)|<1$. Therefore
\[
\liminf_{m\to\infty}S(H_m)\ \ge\ \frac{a+h}{|p'(0)|}\ >\ a+\frac h2 ,
\]
and so $K^*>a$.
\end{proof}

We use Proposition~\ref{prop:bridge} in the following form.

\begin{lemma}\label{lem:pair}
Let $W$ be univalent on $\D$ with $W(0)=0$, and let $F$ be holomorphic on $\D$ with $F(0)=0$ and $F'\neq0$ on $\D$. If $0<\rho<1$, $s>0$, and
\[
|F(t)|\,|W'(0)|\ >\ s\,|F'(0)|\,|W(t)|\qquad\text{for all }t\text{ with }|t|=\rho,
\]
then $K^*>s$.
\end{lemma}

\begin{proof}
The set $\Omega:=W(\rho\D)$ is an analytic Jordan domain whose closure lies in $W(\D)$. The function $f:=(W'(0)/F'(0))\,F\circ W^{-1}$ is holomorphic on $W(\D)$, with $f(0)=0$, $f'(0)=1$ and $f'\neq0$. On $\partial\Omega$, with $z=W(t)$ and $|t|=\rho$, we have $|f(z)/z|=|W'(0)/F'(0)|\,|F(t)/W(t)|>s$. Proposition~\ref{prop:bridge} gives $K^*>s$.
\end{proof}

\section{The map $W$}

The map $\mu(t):=i(1+t)/(1-t)$ sends $\D$ conformally onto the upper half-plane $\HH$, with $\mu(0)=i$ and $\mu'(0)=2i$. Its inverse is $\mu^{-1}(w)=(w-i)/(w+i)$, so that $\mu^{-1}(w)-1=-2i/(w+i)$. Let $P\subset\T\setminus\{1\}$ be a finite nonempty set. For $b\in P$ the point $x_b:=\mu(b)$ is real. For $\lambda>0$ let
\[
\Gamma_\lambda(z):=z+\lambda\sum_{b\in P}\log(z-x_b)\quad(z\in\HH),\qquad \phi_\lambda:=\mu^{-1}\circ\Gamma_\lambda\circ\mu,
\]
with the principal branch of the logarithm.

\begin{lemma}\label{lem:comb}
\begin{enumerate}
\item[(a)] $\phi_\lambda$ is a univalent map of $\D$ into $\D$.
\item[(b)] For every $b\in P$, $\phi_\lambda(t)\to1$ as $t\to b$ in $\D$.
\item[(c)] As $\lambda\to0$, $\phi_\lambda(0)\to0$ and $\phi_\lambda'(0)\to1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We have $\operatorname{Im}\Gamma_\lambda(z)=\operatorname{Im}z+\lambda\sum_b\arg(z-x_b)>0$, so $\Gamma_\lambda$ maps $\HH$ into $\HH$. Further, $\Gamma_\lambda'=1+\lambda\sum_b1/(z-x_b)$ has negative imaginary part on $\HH$. Since $\HH$ is convex, the difference quotient of $\Gamma_\lambda$ between two points of $\HH$, being the mean of $\Gamma_\lambda'$ on the segment between them, has negative imaginary part, and so is not $0$. Hence $\Gamma_\lambda$ is injective.

(b) As $t\to b$, $z=\mu(t)\to x_b$ in $\HH$. Then $\operatorname{Re}\Gamma_\lambda(z)=\lambda\log|z-x_b|+(\text{a term bounded near }x_b)\to-\infty$, so $\Gamma_\lambda(z)\to\infty$, and $\phi_\lambda(t)-1=-2i/(\Gamma_\lambda(z)+i)\to0$. This holds however $t$ approaches $b$.

(c) As $\lambda\to0$, $\Gamma_\lambda(i)\to i$ and $\Gamma_\lambda'(i)\to1$. So $\phi_\lambda(0)=\mu^{-1}(\Gamma_\lambda(i))\to0$, and $\phi_\lambda'(0)=-4\Gamma_\lambda'(i)/(\Gamma_\lambda(i)+i)^2\to1$.
\end{proof}

Figure~\ref{fig:scheme} shows the shape of $\phi_\lambda(\D)$. On each interval of the real axis whose right end is a point $x_b$, including the unbounded interval $(-\infty,\min_bx_b)$, the imaginary part of $\Gamma_\lambda$ is constant and its real part runs from $-\infty$ up to a maximum and back. One checks that $\Gamma_\lambda(\HH)$ is $\HH$ minus horizontal rays going to the left, and $\phi_\lambda(\D)$ is $\D$ minus arcs of circles tangent to $\T$ at the point $1$: the walls of Figure~\ref{fig:scheme}. This description is not used in the proofs.

\begin{proposition}\label{prop:W}
Let $g$ be as in Theorem~\ref{thm:general}, and let $B:=\sup_\D|g|$. For every $\varepsilon\in(0,1)$ and every finite nonempty set $P\subset\T\setminus\{1\}$ we can find a univalent function $W$ on $\D$ with $W(0)=0$ and a number $\theta_0>0$ such that $|W'(0)|\ge1-\varepsilon$, $|W|\le2B$ on $\D$, and $|W(t)|<(1+\varepsilon)|g(1)|$ for every $t\in\D$ with $\dist(t,P)<\theta_0$.
\end{proposition}

Note that the bound $2B$ does not depend on $P$. This is what allows us, in Section~\ref{sec:proof}, to fix the size of $|F|$ before the number of points in $P$.

\begin{proof}
Let $W:=g\circ\phi_\lambda-g(\phi_\lambda(0))$. This is univalent on $\D$ by Lemma~\ref{lem:comb}(a), $W(0)=0$, and $|W|\le2B$. By Lemma~\ref{lem:comb}(c), as $\lambda\to0$ we have $g(\phi_\lambda(0))\to0$ and $W'(0)=g'(\phi_\lambda(0))\phi_\lambda'(0)\to1$. Fix $\lambda$ so small that $|W'(0)|\ge1-\varepsilon$ and $|g(\phi_\lambda(0))|<(\varepsilon/2)|g(1)|$. By Lemma~\ref{lem:comb}(b) and the limit of $g$ at $1$, for each $b\in P$ we have $|g(\phi_\lambda(t))-g(1)|<(\varepsilon/2)|g(1)|$ for all $t\in\D$ near $b$. Since $P$ is finite, this gives $\theta_0$.
\end{proof}

\section{The function $F$}\label{sec:F}

Throughout this section $n\ge8$ is an integer, $\sigma\ge100$, $c_{\sigma}:=2\sigma$, and $R\ge1$, with
\begin{equation}\label{eq:conditions}
200\,\sigma n\le e^{(\sigma-1)/2},\qquad R\le e^{(\sigma-1)/2}.
\end{equation}

\begin{proposition}\label{prop:F}
For all $\varepsilon,\theta>0$ we can find a function $F$, holomorphic on $\D$ with $F(0)=0$ and $F'\neq0$ on $\D$, and a number $r_0\in(0,1)$, such that $0<F'(0)\le(2\sigma)^{1/n}$ and, for every $t$ with $r_0<|t|<1$,
\[
|F(t)|\ge R,\qquad\text{or else both}\quad|F(t)|\ge\frac{n}{n+1}-\varepsilon\quad\text{and}\quad|t^n+1|<\theta .
\]
\end{proposition}

The plan of the proof is as follows (Figure~\ref{fig:plan}). We put $F:=E\circ\xi$, where $E$ is the entire function of Step~1 and $\xi(t)^n=\eta(t^n)$, with $\eta$ a conformal map of $\D$ onto the half strip $\Pi:=\{y:\operatorname{Re}y<\sigma,\ |\operatorname{Im}y|<C\}$, where $C$ is a large odd multiple of $\pi$, chosen last (Step~2; oddness is used in Step~4). Then $|F(t)|=|\Phi(y)|$ with $y=\eta(t^n)$, where $\Phi(y):=E(y^{1/n})$, and as $|t|\to1$ the point $y$ tends to the boundary of $\Pi$. In the band of width $1$ along the right edge $\operatorname{Re}y=\sigma$ we show $|\Phi|\ge R$ (Step~3). In the bands of width $\tfrac12$ along the two horizontal edges, and to the left of $\operatorname{Re}y=-C$, we show that $|\Phi|$ is at least about $n/(n+1)$ (Steps~4 and~5). The rest of $\Pi$ is a compact set, so for $|t|$ close to $1$ the point $y$ lies in one of these regions; it lies outside the right band only when $t^n$ is close to $-1$, that is, when $t$ is close to one of the $n$-th roots of $-1$ (Step~6). On $\Pi$ we have $\operatorname{Re}y<\sigma=c_{\sigma}/2$, so the factor $1-y/c_{\sigma}$ (Step~1) does not vanish there, and it is bounded below in terms of $|y|$ (Step~3): $|1-y/c_{\sigma}|\ge|y|/(6c_{\sigma})$. This lower bound is what lets Step~3 bound $|\Phi|$ from below along the whole right edge, at every height up to $C$, although $C$ is chosen last. The condition $n\ge8$ is used in Step~4.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1]
\begin{scope}[xshift=-3.3cm]
\fill[black!7] (0,0) circle (1.3);
\fill[white] (0,0) circle (0.95);
\draw (0,0) circle (1.3);
\draw[dashed] (0,0) circle (0.95);
\foreach \ang in {22.5,67.5,112.5,157.5,202.5,247.5,292.5,337.5} {
  \draw[line width=2.2pt] (\ang-7:1.13) arc (\ang-7:\ang+7:1.13);
}
\fill (0,0) circle (1.2pt) node[below] {\small $0$};
\node at (0,0.4) {\small $\D$};
\node at (0,-1.62) {\small $r_0<|t|<1$};
\end{scope}
\draw[->] (-1.75,0.15) -- (-0.35,0.15) node[midway,above] {\small $t\mapsto\eta(t^n)$};
\shade[left color=white, right color=black!12] (0,-1.8) rectangle (0.6,1.8);
\fill[black!12] (0.6,-1.8) rectangle (1.2,1.8);
\fill[black!12] (1.2,1.45) rectangle (6.4,1.8);
\fill[black!12] (1.2,-1.8) rectangle (6.4,-1.45);
\fill[black!35] (6.4,-1.8) rectangle (7,1.8);
\draw[dashed] (1.2,-1.45) rectangle (6.4,1.45);
\draw (0.5,1.8) -- (7,1.8) -- (7,-1.8) -- (0.5,-1.8);
\draw[dashed] (0,1.8) -- (0.5,1.8);
\draw[dashed] (0,-1.8) -- (0.5,-1.8);
\node at (3.8,0.35) {\small $\Pi_0$};
\fill (5.2,0) circle (1.2pt) node[below] {\small $0$};
\draw (1.2,-1.8) -- (1.2,-1.9) node[below] {\footnotesize $-C$};
\draw (6.4,-1.8) -- (6.4,-1.9) node[below left, inner sep=1pt] {\footnotesize $\sigma-1$};
\draw (7,-1.8) -- (7,-1.9) node[below right, inner sep=1pt] {\footnotesize $\sigma$};
\node[right, align=left] at (7.1,0) {\small $|\Phi|\ge R$\\[-1pt] \small (Step~3)};
\node[above, inner sep=2pt] at (3.8,1.8) {\small $|\Phi|\ge n/(n+1)$ (Step~4)};
\draw[thin] (0.8,-1.0) -- (0.35,-2.3);
\node[below left, inner sep=1pt] at (0.35,-2.3) {\small $|\Phi|\ge n/(n+1)-\varepsilon$ (Step~5)};
\end{tikzpicture}
\caption{The plan of Section~\ref{sec:F}, for $n=8$, not to scale. The map $t\mapsto\eta(t^n)$ sends $\D$ onto the half strip $\Pi$. Off the compact set $\Pi_0$, Steps~3--5 bound $|\Phi|$ from below (the band at the bottom edge is like the one at the top; in the far left, $\varepsilon$ comes from the choice of $C$ at the end of Step~6). For $r_0<|t|<1$ the point $\eta(t^n)$ lies outside $\Pi_0$, and it lies outside the dark band only when $t$ is close to an $n$-th root of $-1$ (thick arcs; Step~6).}
\label{fig:plan}
\end{figure}

\begin{proof}
\emph{Step 1: the function $E$.} Let
\[
E(\xi):=\int_0^\xi\exp(\zeta^n)\Bigl(1-\frac{\zeta^n}{c_{\sigma}}\Bigr)\,d\zeta .
\]
This is an entire function with $E'(\xi)=\exp(\xi^n)(1-\xi^n/c_{\sigma})$, and $E(\omega\xi)=\omega E(\xi)$ whenever $\omega^n=1$. Integrating by parts, with $E_0(\xi):=\int_0^\xi\exp(\zeta^n)\,d\zeta$ and $\kappa:=1/(c_{\sigma}n)$,
\begin{equation}\label{eq:closed}
E(\xi)=(1+\kappa)E_0(\xi)-\kappa\,\xi\exp(\xi^n).
\end{equation}
On $\C\setminus(-\infty,0]$, with principal branches and $u=\zeta^n$, put
\[
\Phi(y):=E(y^{1/n})=\int_0^yJ(u)\,du,\qquad J(u):=\frac1n\,e^u\chi(u),\qquad \chi(u):=u^{1/n-1}\Bigl(1-\frac{u}{c_{\sigma}}\Bigr).
\]
The function $\Phi$ itself jumps across the negative axis, but since $\Phi(\bar y)=\overline{\Phi(y)}$, its modulus $|\Phi|$ extends continuously to all of $\C$. Every $\xi$ with $\xi^n$ off the negative axis has the form $\omega\,(\xi^n)^{1/n}$ with $\omega^n=1$, so the rotation symmetry of $E$ and continuity give
\begin{equation}\label{eq:EPhi}
|E(\xi)|=|\Phi(\xi^n)|\qquad(\xi\in\C).
\end{equation}
So it suffices to bound $|\Phi|$ on the closed upper half-plane, with boundary values from above on the negative axis.

\emph{Step 2: the half strip and the definition of $F$.} Let $C\ge3\pi$ be an odd multiple of $\pi$, chosen last. Let $\beta:=\pi/(2C)$, $\alpha:=\sinh(\beta\sigma)$, and
\[
\Pi:=\{y:\operatorname{Re}y<\sigma,\ |\operatorname{Im}y|<C\}.
\]
The function $w(y):=\sinh(\beta(y-\sigma))$ maps $\Pi$ conformally onto the left half-plane: $y\mapsto\beta(y-\sigma)$ maps $\Pi$ onto the half strip $\{\operatorname{Re}z<0,\ |\operatorname{Im}z|<\pi/2\}$, which $\sinh$ maps conformally onto the left half-plane. So
\[
\Theta(y):=\frac{\alpha+w(y)}{\alpha-w(y)}
\]
maps $\Pi$ conformally onto $\D$, with $\Theta(0)=0$ since $w(0)=-\alpha$. Let $\eta:=\Theta^{-1}:\D\to\Pi$. Then $\eta(0)=0$, and from $w(\eta(t))=-\alpha(1-t)/(1+t)$ we get
\[
\eta'(0)=\frac{2\alpha}{\beta\cosh(\beta\sigma)}=\frac{2\tanh(\beta\sigma)}{\beta}\in(0,2\sigma].
\]
The quotient $\eta(t)/t$ has no zero on $\D$, so
\[
\xi(t):=t\left(\frac{\eta(t^n)}{t^n}\right)^{1/n},
\]
with the branch that is positive at $t=0$, is holomorphic on $\D$. It satisfies $\xi(t)^n=\eta(t^n)$ and $\xi(\omega t)=\omega\xi(t)$ for $\omega^n=1$. These two identities show that $\xi$ is injective: if $\xi(t_1)=\xi(t_2)$, then $\eta(t_1^n)=\eta(t_2^n)$, so $t_1^n=t_2^n$ and $t_2=\omega t_1$ with $\omega^n=1$; then $\xi(t_1)=\xi(t_2)=\omega\xi(t_1)$, so $\omega=1$ or $\xi(t_1)=0$, that is, $t_1=t_2=0$. Hence $\xi'\neq0$. Now let $F:=E\circ\xi$. Then $F(0)=0$, and
\[
F'(t)=\exp(\eta(t^n))\Bigl(1-\frac{\eta(t^n)}{c_{\sigma}}\Bigr)\xi'(t)\neq0,
\]
because $\operatorname{Re}\eta<\sigma<c_{\sigma}$. Also $F'(0)=\eta'(0)^{1/n}\le(2\sigma)^{1/n}$. By \eqref{eq:EPhi},
\begin{equation}\label{eq:Fboundary}
|F(t)|=|\Phi(\eta(t^n))|\qquad(t\in\D).
\end{equation}

\emph{Step 3: the right band, $\sigma-1\le\operatorname{Re}y<\sigma$: here $|\Phi(y)|\ge R$.} Let $y=x+i\tau$ with $\tau\ge0$ and $\sigma-1\le x<\sigma$, so that $|y|\ge x\ge99$. Since $\operatorname{Re}y\le c_{\sigma}/2$, we have $1+|y|/c_{\sigma}\le6|1-y/c_{\sigma}|$: if $|y|\le2c_{\sigma}$, then $|1-y/c_{\sigma}|\ge1-\operatorname{Re}y/c_{\sigma}\ge\tfrac12$ and $1+|y|/c_{\sigma}\le3$; if $|y|>2c_{\sigma}$, then $|1-y/c_{\sigma}|\ge|y|/c_{\sigma}-1\ge|y|/(2c_{\sigma})$ and $1+|y|/c_{\sigma}\le3|y|/(2c_{\sigma})$. Hence $|1-y/c_{\sigma}|\ge|y|/(6c_{\sigma})$. Let $T_0:=(1/n)e^x|\chi(y)|$, the modulus of the main term $(1/n)e^y\chi(y)$. Then
\[
T_0\ \ge\ \frac{e^x|y|^{1/n}}{6c_{\sigma}n}.
\]
To bound the rest of $\Phi(y)$, note that the function $\Phi(u)-(1/n)e^u\chi(u)$ has derivative $-(1/n)e^u\chi'(u)$, since $\Phi'=J=(1/n)e^u\chi$. Integrate this derivative along the horizontal segment from $y_0:=x/2+i\tau$ to $y$. For $u$ on this segment, $|y|/2\le|u|\le|y|$ and $|c_{\sigma}-u|\ge\sigma$. So $|\chi(u)|\le2(1+|y|/c_{\sigma})|y|^{1/n-1}\le12|\chi(y)|$ (the first step uses $|y|/2\le|u|\le|y|$, the second $1+|y|/c_{\sigma}\le6|1-y/c_{\sigma}|$), and $|\chi'(u)/\chi(u)|\le1/|u|+1/|c_{\sigma}-u|\le3/(\sigma-1)$. Therefore
\[
\Bigl|\Phi(y)-\frac1ne^y\chi(y)\Bigr|\ \le\ |\Phi(y_0)|+\frac1ne^{x/2}|\chi(y_0)|+\frac1n\int_{x/2}^{x}e^v\,\frac{36|\chi(y)|}{\sigma-1}\,dv .
\]
We bound the three terms on the right in turn.
\begin{itemize}
\item[(i)] Put $\xi_0:=y_0^{1/n}$, so that $\Phi(y_0)=E(\xi_0)$. On the segment from $0$ to $\xi_0$ we have $|\exp(\zeta^n)|\le e^{x/2}$, so $|E_0(\xi_0)|\le|\xi_0|e^{x/2}$; also $|\xi_0\exp(\xi_0^n)|=|\xi_0|e^{x/2}$. By \eqref{eq:closed}, $|y_0|\le|y|$ and the lower bound for $T_0$,
\[
|\Phi(y_0)|\le(1+2\kappa)|y_0|^{1/n}e^{x/2}\le2|y|^{1/n}e^{x/2}\le12c_{\sigma}n\,e^{-x/2}\,T_0\le\frac{24}{200}\,T_0 ,
\]
the last step because $12c_{\sigma}n\,e^{-x/2}=24\sigma n\,e^{-x/2}\le24\sigma n\,e^{-(\sigma-1)/2}\le24/200$ by \eqref{eq:conditions}.
\item[(ii)] Since $|\chi(y_0)|\le12|\chi(y)|$, the second term is at most $12e^{-x/2}T_0\le10^{-4}\,T_0$, as $x\ge99$.
\item[(iii)] Since $\int_{x/2}^xe^v\,dv\le e^x$, the third term is at most $36T_0/(\sigma-1)\le(36/99)\,T_0$.
\end{itemize}
Since $24/200+10^{-4}+36/99<1/2$, the total is at most $T_0/2$, and
\[
|\Phi(y)|\ \ge\ \frac{T_0}{2}\ \ge\ \frac{e^x}{24\sigma n}\ \ge\ \frac{e^{\sigma-1}}{24\sigma n}\ \ge\ \frac{200}{24}\,e^{(\sigma-1)/2}\ \ge\ R .
\]

\emph{Step 4: the band $C-\tfrac12\le\operatorname{Im}y<C$: here $|\Phi(y)|\ge n/(n+1)$, if $10c_{\sigma}\le C-\tfrac12$.} Fix $\tau$ in this range, and let $u=v+i\tau$ run along the horizontal line. Write
\[
J(u)=\frac{1}{nc_{\sigma}}\,e^v\,\bigl(-e^{i\tau}\bigr)\,u^{1/n}\Bigl(1-\frac{c_{\sigma}}{u}\Bigr).
\]
Since $C$ is an odd multiple of $\pi$, the factor $-e^{i\tau}$ has argument in $[-\tfrac12,0]$. The factor $e^{-i\pi/n}u^{1/n}$ has argument in $(-\pi/n,0)$. And $|c_{\sigma}/u|\le1/10$, so $1-c_{\sigma}/u$ has argument of modulus at most $0.11$. Since $\tfrac12+\pi/8+0.11<\pi/2$, with $n\ge8$ the total argument of $e^{-i\pi/n}J(u)$ has modulus below $\pi/2$, so $\operatorname{Re}(e^{-i\pi/n}J)>0$ along the whole line, and $\operatorname{Re}(e^{-i\pi/n}\Phi)$ increases along it as $v$ increases. As $v\to-\infty$, $\Phi(v+i\tau)-\Phi(v)\to0$, where $\Phi(v)$ is the boundary value from above. Indeed, on the vertical segment from $v$ to $v+i\tau$, of length less than $C$, we have $|J|\le(1/n)e^{v}(1+(|v|+C)/c_{\sigma})$ once $|v|\ge1$, because then $|u|^{1/n-1}\le1$ and $|1-u/c_{\sigma}|\le1+(|v|+C)/c_{\sigma}$. So the integral of $J$ over the segment is at most $C$ times this bound, which tends to $0$. On the negative axis $\Phi(-r^n)=e^{i\pi/n}\int_0^r\exp(-\zeta^n)(1+\zeta^n/c_{\sigma})\,d\zeta$. So the limit of $\Phi$ at the far left of the line is $e^{i\pi/n}\Lambda_n$, where
\[
\Lambda_n:=\int_0^\infty\exp(-\zeta^n)\Bigl(1+\frac{\zeta^n}{c_{\sigma}}\Bigr)\,d\zeta\ \ge\ \int_0^1(1-\zeta^n)\,d\zeta=\frac{n}{n+1}.
\]
Hence $|\Phi(y)|\ge\operatorname{Re}(e^{-i\pi/n}\Phi(y))\ge n/(n+1)$.

\emph{Step 5: the far left, $\operatorname{Re}y\le-C$, $0\le\operatorname{Im}y<C$: here $|\Phi(y)|\ge n/(n+1)-(C/n)e^{-C}(1+2C/c_{\sigma})$.} Let $y=x+i\tau$. On the negative axis, $|\Phi(x)|\ge\int_0^1(1-\zeta^n)\,d\zeta=n/(n+1)$, because $|x|^{1/n}\ge1$. On the vertical segment from $x$ to $y$, of length at most $C$, we have $1\le|u|\le|x|+C$, so $|J(u)|\le(1/n)e^{x}(1+(|x|+C)/c_{\sigma})\le(1/n)e^{-C}(1+2C/c_{\sigma})$, the last step because the middle expression decreases as $|x|$ grows. Integrating $J$ along this segment gives $|\Phi(y)-\Phi(x)|\le(C/n)e^{-C}(1+2C/c_{\sigma})$, and the bound follows.

\emph{Step 6: where $\eta$ goes, and the conclusion.} Let
\[
\Pi_0:=\{y:-C\le\operatorname{Re}y\le\sigma-1,\ |\operatorname{Im}y|\le C-\tfrac12\},
\]
a compact subset of $\Pi$, and let $r_0:=(\max_{\Pi_0}|\Theta|)^{1/n}<1$. Let $r_0<|t|<1$ and $y:=\eta(t^n)$. Then $|\Theta(y)|=|t|^n>r_0^n=\max_{\Pi_0}|\Theta|$, so $y\notin\Pi_0$. If $\operatorname{Re}y>\sigma-1$, Step 3 and \eqref{eq:Fboundary} give $|F(t)|\ge R$. Otherwise $\operatorname{Re}y<-C$ or $|\operatorname{Im}y|>C-\tfrac12$, and Steps 4 and 5 bound $|F(t)|$ from below. In this case $t^n$ is close to $-1$. Indeed $|\sinh(a_1+ia_2)|^2=\sinh^2a_1+\sin^2a_2$ shows that $|w(y)|\ge\sinh(\pi/2)$ if $\operatorname{Re}y<-C$, and $|w(y)|\ge\cos(\pi/(4C))\ge\tfrac12$ if $|\operatorname{Im}y|>C-\tfrac12$. Since $1+t^n=2\alpha/(\alpha-w)$ and $|\alpha-w|\ge|w|$ for $\operatorname{Re}w<0$, we get $|t^n+1|\le4\alpha$.

Given $\varepsilon,\theta>0$, choose $C$ so large that $10c_{\sigma}\le C-\tfrac12$, that $(C/n)e^{-C}(1+2C/c_{\sigma})\le\varepsilon$, and that $4\alpha=4\sinh(\pi\sigma/(2C))<\theta$. This proves the proposition.
\end{proof}

\section{Proof of the theorems}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{thm:general}]
Let $B:=\sup_\D|g|$, so that $B\ge|g(1)|$, and let $R:=2B/|g(1)|\ge2$. Let $\varepsilon\in(0,1)$. For a large integer $\ell$ put $\sigma:=\ell$ and $n:=\ell^2$. Since $R$ does not depend on $\ell$, taking $\ell$ large we have $\sigma\ge100$, $n\ge8$, the conditions \eqref{eq:conditions}, the bound $(2\sigma)^{1/n}\le1+\varepsilon$ (by Bernoulli's inequality, $(1+\varepsilon)^{\ell^2}\ge1+\ell^2\varepsilon\ge2\ell$), and $n/(n+1)\ge1-\varepsilon/2$.

Let $P:=\{b_1,\dots,b_n\}$ be the set of $n$-th roots of $-1$; it does not contain $1$. Let $W$ and $\theta_0$ be as in Proposition~\ref{prop:W}. By compactness there is $\theta>0$ with $|t^n+1|\ge\theta$ for all $t\in\overline\D$ with $\dist(t,P)\ge\theta_0$. Let $F$ and $r_0$ be as in Proposition~\ref{prop:F}, for $\varepsilon/2$ and this $\theta$, and fix $\rho\in(r_0,1)$. Let $|t|=\rho$.
\begin{itemize}
\item If $|t^n+1|<\theta$, then $\dist(t,P)<\theta_0$, so $|W(t)|<(1+\varepsilon)|g(1)|$. Also $|F(t)|\ge1-\varepsilon$, because $R\ge2$ and $n/(n+1)-\varepsilon/2\ge1-\varepsilon$. So $|F(t)|/|W(t)|>(1-\varepsilon)/((1+\varepsilon)|g(1)|)$.
\item If $|t^n+1|\ge\theta$, then $|F(t)|\ge R$ by Proposition~\ref{prop:F}, since its other case needs $|t^n+1|<\theta$. Also $|W(t)|\le2B$, so $|F(t)|/|W(t)|\ge R/(2B)=1/|g(1)|>(1-\varepsilon)/((1+\varepsilon)|g(1)|)$.
\end{itemize}
So Lemma~\ref{lem:pair} applies with $s=(1-\varepsilon)|W'(0)|/((1+\varepsilon)|g(1)|F'(0))$. Using $|W'(0)|\ge1-\varepsilon$ and $F'(0)\le1+\varepsilon$,
\[
K^*\ >\ \Bigl(\frac{1-\varepsilon}{1+\varepsilon}\Bigr)^{2}\frac{1}{|g(1)|}.
\]
Letting $\varepsilon\to0$ gives the theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $k$ be the Koebe function, and for $0<\delta<1$ let $g(t):=k(\delta t)/\delta=t/(1+\delta t)^2$. Then $g$ is univalent on $\D$ and continuous on $\overline\D$, $|g|\le(1-\delta)^{-2}$, $g(0)=0$, $g'(0)=1$, and $g(1)=(1+\delta)^{-2}$. Theorem~\ref{thm:general} gives $K^*\ge(1+\delta)^2$, and letting $\delta\to1$ gives $K^*\ge4$. Smale's theorem gives $K^*\le4$. So $K^*=4$, and $\lim_{d\to\infty}K(d)=K^*$ because $K(d)$ does not decrease with $d$ \cite{Crane2006}.
\end{proof}

\section{Remarks}

\begin{remark}[Why the method stops at 4]\label{rem:why4}
Let $F,W,\rho,s$ be as in Lemma~\ref{lem:pair}, normalized so that $F'(0)=W'(0)=1$. Then $s<4$. Let $r$ be the largest radius for which the branch $\psi$ of $F^{-1}$ at $0$ extends to the disc $\{|v|<r\}$ with values in $\rho\D$. The branch $\psi$ cannot map $\{|v|<r\}$ into a disc $\{|t|\le\rho'\}$ with $\rho'<\rho$. Indeed, otherwise, since $F'\ne0$, the inverse function theorem and compactness give one radius $r_*>0$ such that for every $z_0$ with $|z_0|\le\rho'$, $F$ has an inverse branch with values in $\rho\D$ on the disc of radius $r_*$ about $F(z_0)$, taking $F(z_0)$ to $z_0$. Taking $z_0=\psi(v_1)$ with $r-r_*/2<|v_1|<r$, these branches continue $\psi$ to discs that cover $\{r\le|v|<r+r_*/2\}$; two of these discs that meet do so in a convex set that meets $\{|v|<r\}$ (it contains the midpoint of their centres), where both continuations equal $\psi$. So $\psi$ would extend to $\{|v|<r+r_*/2\}$ with values in $\rho\D$, against the choice of $r$. Hence there are points $v_k$ with $|\psi(v_k)|\to\rho$; then $|v_k|\to r$, since $\psi$ maps each disc $\{|v|\le r'\}$ with $r'<r$ onto a compact subset of $\rho\D$. Passing to a subsequence, $\psi(v_k)$ tends to a point $t^*$ with $|t^*|=\rho$, and then $|F(t^*)|=\lim|v_k|=r$. In particular $r\ge\min_{|t|=\rho}|F(t)|$. Schwarz's lemma, applied to $\psi$, gives $r\le\rho$, so $\min_{|t|=\rho}|F(t)|\le\rho$: this is the bound on the first factor used in the introduction. The function $W\circ\psi$ is univalent on this disc, with derivative $1$ at $0$, and $W(t^*)$ is a boundary point of its image, so $|W(t^*)|\ge r/4$ by Koebe's theorem. The hypothesis gives $r=|F(t^*)|>s|W(t^*)|\ge sr/4$. This is Smale's argument, carried over to the pair $(F,W)$. Jatar and Ng use the same two bounds in \cite[Theorem~7.1, Remark~7.3]{JatarNg}.
\end{remark}

\begin{remark}[Why $f$ cannot be injective]\label{rem:noninj}
If $f$ in Proposition~\ref{prop:bridge} has no zero other than $0$ on $\overline\Omega$, for instance if it is univalent, then $z/f$ is holomorphic on $\overline\Omega$ with value $1$ at $0$, and the maximum principle gives $\min_{\partial\Omega}|f(z)/z|\le1$. So $\min_{\partial\Omega}|f(z)/z|>1$ requires $f$ to have zeros other than $0$ on $\overline\Omega$. The function $F$ of Section~\ref{sec:F} has such zeros $t$; the points $\eta(t^n)$ lie inside the compact set $\Pi_0$, since Steps~3--5 bound $|\Phi|$ from below off $\Pi_0$. By Jensen's formula for $F(t)/t$, the mean of $\log|F|$ over $\rho\T$ equals $\log(\rho|F'(0)|)+\sum_k\log(\rho/|t_k|)$, summed over the zeros $t_k\ne0$ of $F$ in $\rho\D$. For $\rho$ close to $1$, $|F|$ is large on most of $\rho\T$ and bounded below on the rest (Steps~3--6), so this mean is large, while $\log(\rho|F'(0)|)$ is near $0$. The zeros supply the difference.
\end{remark}

\begin{remark}[The constant of Smale's Problem 1A]\label{rem:names}
The constant of \cite[Theorem~5.1]{JatarNg}, called $K$ there, is the one in Smale's Problem 1A \cite{Smale1981}, in the form of \cite[Section~5]{JatarNg}:
\[
K_{\mathrm{1A}}:=\sup_{j\ge2}\ \sup_p\ \min_{p'(c)=0}\Bigl|\frac{p^{(j)}(0)}{j!}\Bigr|^{1/(j-1)}|p(c)|\qquad(p(0)=0,\ p'(0)=1),
\]
in which $|p(c)|$ is not divided by $|c|$. The proof of \cite[Theorem~5.1]{JatarNg} applies a variant of the reduction of Proposition~\ref{prop:bridge} \cite[Proposition~5.2]{JatarNg} to the inverse of the Koebe function. That argument does not give $K^*$, because for that function $|f(z)/z|$ is small at boundary points far from $0$.
\end{remark}

\section{Discussion}\label{sec:discussion}

Theorem~\ref{thm:main} settles the exact value $K^*=4$, closing the interval $1.1559<K^*\le4$ that remained after \cite{Goel1159,Smale1981}. We end with three questions.

\emph{How fast does $K(d)$ tend to $4$?} From above, $K(d)\le4^{(d-2)/(d-1)}$ \cite{BeardonMindaNg} and $K(d)<4-2.263/\sqrt d$ for $d\ge8$ \cite{Crane2007}. From below, Theorem~\ref{thm:main} gives only the limit: our proof is not effective. In a subsequent paper \cite{GoelRate}, we establish explicit upper and lower bounds on the rate at which $K(d)$ approaches~$4$.

\emph{Which is the least degree $d$ with $K(d)>1-1/d$?} In its full strength, Smale's conjecture is $K(d)=1-1/d$; this holds for $d\le4$ \cite[Section~1]{Crane2007}, and $K(d)>1$ for every $d\ge29{,}984$ \cite[Section~1 and Theorem~A.1]{AdamczewskiColbrook}. So this degree lies between $5$ and $29{,}984$.

\emph{Blaschke products.} In the notation of Jatar and Ng, $M=B$ \cite[Theorem~1.2]{JatarNg}, where $B$ is the supremum of constants $B_d$, $d\ge1$, defined with Blaschke products of degree at most $d$; they prove $B_1<\sqrt{7/5}$ and $B_d<4-529(\log 2)^2/(576\,d^2)$ \cite[Theorem~1.3]{JatarNg}. By Theorem~\ref{thm:main}, $B=4$, so $B_1<B$. This answers two of the three questions that \cite[Section~9]{JatarNg} calls open: whether $B_1=B$, and whether $M=4$. The third, whether $B_d$ is strictly increasing in $d$, remains.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.


\begin{thebibliography}{99}\def\UrlBreaks{\do\/}\def\UrlBigBreaks{}\def\UrlNoBreaks{\do\(\do\[\do\{\do\<\do\:}
\bibitem{LeanMVP} T.~Adamczewski, Smale's mean value conjecture ($K = 1$): disproof, GitHub repository, 2026, \url{https://github.com/tadamcz/mean-value-problem}
\bibitem{AdamczewskiColbrook} T.~Adamczewski and M.~J.~Colbrook, From boundary geometry to counterexamples in Smale's mean value problem, arXiv:2610.36158v1, 2026.
\bibitem{BeardonMindaNg} A.~F.~Beardon, D.~Minda and T.~W.~Ng, Smale's mean value conjecture and the hyperbolic metric, \emph{Math. Ann.} \textbf{322} (2002), 623--632.
\bibitem{Crane2006} E.~Crane, Extremal polynomials in Smale's mean value conjecture, \emph{Comput. Methods Funct. Theory} \textbf{6} (2006), no.~1, 145--163.
\bibitem{Crane2007} E.~Crane, A bound for Smale's mean value conjecture for complex polynomials, \emph{Bull. Lond. Math. Soc.} \textbf{39} (2007), no.~5, 781--791.
\bibitem{GGTW2025} B.~Georgiev, J.~G\'omez-Serrano, T.~Tao and A.~Z.~Wagner, Mathematical exploration and discovery at scale, arXiv:2511.02864v3, 2025.
\bibitem{Gexp} D.~Goel, Expanded Version of ``Smale's mean value constant (1981) equals 4'', 2026, Hexagon \url{https://hexagonmath.org/2611.00283} and Zenodo \url{https://doi.org/10.5281/zenodo.24069916} with Palomar entry \url{https://palomar-registry.org/entry?id=PALOMAR-2026-11-12-000015&version=1}
\bibitem{Goel1159} D.~Goel, Smale's mean value constant (1981) exceeds 1.1559, 2026, Hexagon \url{https://hexagonmath.org/2611.00258} and Zenodo \url{https://doi.org/10.5281/zenodo.23731800}
\bibitem{GoelRate} D.~Goel, How fast Smale's mean value constants (1981) approach 4, 2026, Hexagon \url{https://hexagonmath.org/2611.01216} and Zenodo \url{https://doi.org/10.5281/zenodo.24288566} with Palomar entry \url{https://palomar-registry.org/entry?id=PALOMAR-2026-11-29-000013&version=1}
\bibitem{Hilbert} D.~Hilbert, \"Uber die Entwickelung einer beliebigen analytischen Function einer Variabeln in eine unendliche nach ganzen rationalen Functionen fortschreitende Reihe, \emph{G\"ottinger Nachrichten} (1897), 63--70.
\bibitem{JatarNg} A.~Jatar and T.~W.~Ng, Smale's mean value constant and admissible univalent Blaschke pairs, arXiv:2610.21472v2, 2026.
\bibitem{NagyTotik} B.~Nagy and V.~Totik, Sharpening of Hilbert's lemniscate theorem, \emph{J. Anal. Math.} \textbf{96} (2005), 191--223.
\bibitem{Ransford} T.~Ransford, \emph{Potential Theory in the Complex Plane}, London Math. Soc. Student Texts \textbf{28}, Cambridge Univ. Press, Cambridge, 1995.
\bibitem{Smale1981} S.~Smale, The fundamental theorem of algebra and complexity theory, \emph{Bull. Amer. Math. Soc. (N.S.)} \textbf{4} (1981), 1--36.
\bibitem{Smale1998} S.~Smale, Mathematical problems for the next century, second version, August~7, 1998, \url{https://www.fim.uni-passau.de/fileadmin/dokumente/fakultaeten/fim/lehrstuhl/muller/SmaleProblems1998.pdf}
\bibitem{Smale2000} S.~Smale, Mathematical problems for the next century, in \emph{Mathematics: Frontiers and Perspectives} (V.~Arnold, M.~Atiyah, P.~Lax and B.~Mazur, eds.), Amer. Math. Soc., Providence, RI, 2000, 271--294.
\end{thebibliography}
\end{document}